\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Ent}{\operatorname{Ent}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Dir}{\mathcal E}
\allowdisplaybreaks
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Universal Cutoff Profiles from a Single Local Spin Rule}}
\title{Universal Cutoff Profiles from a Single Local Spin Rule}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
Consider a continuous-time spin system on a square torus. Each site
at rate one resamples its symbol uniformly within a class specified by
its neighbors and its present symbol. We give a construction with
uniform product equilibrium, irreducibility at every large size and
spectral gap at least $1/5$. One fixed translation-invariant rule has
total-variation cutoff and realizes every probability law on the real
line as a subsequential transition profile at a common centering and
window. The construction works for any prescribed rational
window exponent strictly between $1$ and $3/2$. For limits through all sizes we give an exact computability
criterion. Deciding cutoff is $\Pi^0_3$-complete even for rules with
the above gap bound and mixing time of order $L^{3/2}$. The mechanism
prescribes a first-passage distribution on an exponentially rare
subset of the full configuration space. An estimate for spreading
and equilibration makes the time after the first passage negligible.
\end{abstract}

\section{Results}
Let $\Lambda_L=(\Z/L\Z)^2$ and let $\Sigma$ be a finite alphabet.
At each site an independent rate-one clock rings. The symbols in
a fixed finite neighborhood excluding the site specify a partition
of $\Sigma$. Replace the current letter by a uniform member of its
class. The partition table, the alphabet and the neighborhood stay
fixed as $L$ varies, and the same rule applies at all sites.
The uniform product law $\pi_L$ is reversible. Each local update
is an orthogonal projection in $L^2(\pi_L)$. Our assertions about
finite systems start when the neighborhood embeds in the torus.

Write $P_t$ for the semigroup and
\[
 d_L(t)=\max_{\xi\in\Sigma^{\Lambda_L}}
           \|P_t(\xi,\cdot)-\pi_L\|_{\TV},\qquad
 t_L(a)=\inf\{t:d_L(t)\le a\}.
\]
Cutoff means that $t_L(1/4)\to\infty$ and
$t_L(a)/t_L(1-a)\to1$ whenever $0<a<1/2$. We use
\[
 v=3/5,\qquad A_L=L^{3/2},\qquad B_L=L^{1+\beta},\qquad \beta\in\mathbb Q,\quad 0<\beta<1/2.
\]
Fix $\beta$ before choosing the rule. We call $\mu$ a profile in the indicated window if
\begin{equation}\label{window}
 d_L((A_L+sB_L)/v)\ \longrightarrow\ \mu((s,\infty))
\end{equation}
at all continuity points of the probability law $\mu$ on $\R$.
This convention allows jumps. For continuous limits it gives
ordinary pointwise convergence, uniform on bounded intervals.
Call a law approximable if it is the weak limit of a computable
sequence of finitely supported rational probability measures with
rational atoms. No effective speed of weak convergence is required.

\begin{theorem}\label{profiles}
One fixed rule has cutoff at $A_L/v$ and has \emph{every}
probability law on $\R$ as a subsequential profile in
\eqref{window}. For limits along all sizes the possible profiles
are exactly the approximable probability laws. The realizing rules
are irreducible with spectral gap at least $1/5$ at every admissible
size. The infinite product equilibrium also has positive spectral gap.
\end{theorem}

\begin{theorem}\label{decide}
For local partition tables, deciding cutoff is $\Pi^0_3$-complete.
Hardness holds with the promises of irreducibility, gap at least
$1/5$ and $t_L(1/4)\asymp L^{3/2}$. There is also a fixed
rule satisfying the promises for which every probability law
$\mu$ on $[1,2]$ occurs on a subsequence in the sense
\[
 d_L(s A_L/v)\longrightarrow\mu((s,\infty))
\]
at all positive continuity points.
\end{theorem}

In particular divergence of the product of the gap and mixing time
allows very different behavior even for these spatially homogeneous
updates. We do not assume transitivity on the \emph{configuration}
space or a curvature lower bound. Our partition tables are more
general than the binary monotone facilitation rules of classical
kinetically constrained models \cite{cmrt,mmt}. Chleboun's recent
linear mixing and pre-cutoff results \cite{chl} treat oriented
constraints with boundary conditions. The local product condition
of Pedrotti and Salez \cite{ps} uses an evolving reference law.
The gap here is the ordinary equilibrium gap.

The relation between hitting times and cutoff has a substantial
literature, including \cite{bhp}. Here we need uniform control at
a prescribed window for one fixed microscopic dynamics. We first
establish a way to insert a directed tree, traversed by a reversible
walk, in a set of equilibrium probability $p^{L^2}$. We prove
relaxation and total-variation estimates for the resulting process.
Only after these estimates do we specify how a finite table can
draw trees of the required shapes for all large sizes.

\section{Local updates and the equilibrium gap}
Use many colors of a blank and finitely many active symbols.
Let $p$ be the fraction of active symbols. We will choose $p$
sufficiently small, say $p\le 2^{-500}$, and write $q=1-p$.
Colors of a coarse symbol have identical effects on the rules.
The active symbols carry classical labels. The labels on the
all-active set $U$ are subject to finitely many local checks.
Passing these checks specifies disjoint finite rooted trees, oriented
away from the root, with one or two children at internal vertices.
Tree edges are nearest-neighbor bonds and distinct trees use
disjoint vertices. Each leaf has a distinct adjacent spectator
outside the trees. The labels, including the edge directions, are
static under the moves inside the legal region. Invalid labels
are allowed as states of the chain.

At a nonroot vertex put a bit on the incoming edge, stored at the
vertex. Bit zero has one color and bit one has four. All other
vertices, spectators and unused sites need no bit. In addition
to the label checks impose the following \emph{structural} checks
on the paths. No occupied edge may have an unoccupied predecessor,
and two outgoing siblings cannot both be occupied. The root is
regarded as occupied. With valid labels, the structurally legal
configurations of a tree are exactly the paths from the root to
a vertex, including the empty path. Call the endpoint the position.
There is a further check at each spectator that the corresponding
leaf bit is zero. Every check has a designated center. Call a site
bad when one of its centered checks fails. A configuration in $U$
with no bad site is called clean.

Here is the complete type of the partition table.
\begin{enumerate}
\item If a neighbor in the fixed inspection neighborhood is blank,
use the one-class partition. Include at least the four nearest
neighbors in this neighborhood.
\item Otherwise the blank colors and all active letters that would
be bad at the center form one class. For each fixed label pair
the two bit values in a single class if both are good at the center
and all structural checks involving the bit pass for both choices.
The remaining good coarse symbols have individual color classes.
\end{enumerate}
Checks involving a bit include all local edge tests in which it
appears. Enlarge the inspection radius to read the union of their
supports. On malformed label neighborhoods the finitely many
tests can be evaluated by requiring declared local types to agree,
with any missing required edge data declared invalid. The pairing
never changes a structural failure, and it ignores a spectator
test affected by a flip at another site. Only the spectator itself
is bad when a legal path ends at a leaf. In particular reaching a
leaf is allowed.

Until first reaching a leaf from a clean configuration, the coarse
positions perform independent walks, each jumping to each child at
rate $4/5$ and to the parent at rate $1/5$. Indeed the allowed
flips are precisely the addition and deletion of the last edge.
From a bad site the rate of producing a blank is at least $q$.
A move from the blank class to an active symbol with no other
blanks present always produces a bad site. The same holds for
an active-to-active change within the bad class.

\begin{lemma}\label{bulk}
On a finite connected nearest-neighbor graph of maximum degree
four, let $H_i$ be the full site resampling Dirichlet operator
at $i$ multiplied by the indicator that some neighbor is blank.
On the set $V$ of configurations with a blank the sum has
gap at least $1-4\sqrt p$ after collapsing the blank colors.
Here a site has just one coarse blank and any finite active alphabet
of total probability $p$.
\end{lemma}
\begin{proof}
Each $H_i$ is a projection. Nonadjacent terms commute.
For adjacent $i,j$, freeze all other letters. The two constraints
are each either one or the indicator of the other site being blank.
If both are one the terms commute. Otherwise
$\|H_i H_j\|\le\sqrt p$, since the product of the centered
projection at one site and its rank-one blank indicator has norm
$\sqrt p$. For projections of product norm at most $c$ the
anticommutator is bounded below by $-c$ times their sum, by
Cauchy--Schwarz on the ranges. Thus
$(\sum H_i)^2\ge(1-4\sqrt p)\sum H_i$.
All configurations with a blank communicate by spreading blanks
to the entire graph and reversing the moves. On $U$ the operator
vanishes. This proves the assertion.
\end{proof}

\begin{proposition}\label{gap}
If every legal all-active labeling has a nonempty collection of
trees of positive depth as above, the chain has gap at least $1/5$
and is irreducible. The conclusion also holds if no legal
labeling exists.
\end{proposition}
\begin{proof}
The local averaging projections preserve functions of the coarse
symbols. Their ranges consist of functions constant on colors at
the updated site. The sum of their Dirichlet operators therefore
dominates the sum of the independent color resampling Dirichlet
operators, which is at least one on the orthogonal complement of
coarse functions. It suffices to work on coarse functions.

Subtract the conditional mean of a function $f$ on $V=U^c$.
Write $\|f\|_S^2=\pi_L(1_S |f|^2)$. The transitions inside
$V$ contribute at least $(1-4\sqrt p)\|f\|_V^2$ by
Lemma~\ref{bulk}. For transitions from $U$ to $V$ use
\[
 |a-b|^2\ge \tfrac34|a|^2-3|b|^2 .
\]
The total reverse rate into $U$ is at most $p$ from any state
of $V$, since it can only remove a unique blank and at most a
fraction $p$ of the class containing all blank colors is active.
By reversibility the last display adds at least
\[
 \tfrac34 q\,\pi_L(1_U\,\#\{\text{bad sites}\}|f|^2)
                  -3p\|f\|_V^2 .
\]
Discard all other transitions except the tree flips in structurally
legal active configurations. A structural failure already costs at
least $3q/4$. For each legal labeling the remaining operator is
a sum over trees of walk generators with sign reversed and killing
$3q/4$ at every leaf. Conjugate each by the square root of its
product weights, proportional in square to $4^{\mathrm{depth}}$.
Each edge now has off-diagonal entry $-2/5$. At the root the
diagonal exceeds the sum of absolute off-diagonal entries by
at least $2/5$, at a nonroot internal vertex by at least $1/5$,
and at a leaf by $3q/4-1/5$. Thus the full form dominates
$\|f\|^2/5\ge\Var_{\pi_L}(f)/5$. This proves both conclusions.
\end{proof}

For any cylinder function on the infinite lattice the variance
and Dirichlet form coincide with those on all sufficiently large
tori. The Poincar\'e inequality thus holds on the local core and
on its form closure for the infinite product equilibrium.

\section{Returning from an exceptional configuration}
We use trees with a size parameter $W\le L$. Assume that the
maximum depth is at most $C W^{3/2}$ and every leaf has a final
unbranched segment of length at least $c W$. The constants may
be adjusted for a finite set of small widths. A single path is
allowed. In what follows $C,c>0$ denote constants independent of
the torus size, whose values may change.

\begin{lemma}\label{regen}
From any all-active configuration with a bad site the time
$\sigma$ to see a blank satisfies
$\pr(\sigma>t)\le C\exp(-c t^{1/4})$.
\end{lemma}
\begin{proof}
While some site is bad the total rate of producing a blank is at
least $q$. The time until a blank or a clean configuration has
tail at most $e^{-qt}$. Moreover the probability of producing a
blank before becoming clean is bounded below uniformly. Fix
a bad site and require that its clock be the first to ring in
the finite support of all its tests and that it produce a blank.

The last bad site cannot disappear by an exchange in the bad
class. A good flip cannot remove a structural failure. Hence a
return to clean must leave a position one edge back from a leaf.
Consider the evolution from that position until the next bad
site occurs anywhere. This duration is bounded in law by the
time to a leaf in the indicated tree. Away from the leaves, the
depth increases at rate at least $4/5$ and decreases at rate at
most $1/5$. Up to absorption its displacement dominates that
of a difference of two independent Poisson processes with these
rates, by adding forward jumps and suppressing backward jumps.
Consequently for $t\ge C_1 W^{3/2}$ the probability of no
absorption by $t$ is at most $C e^{-ct}$, by the exponential
moment of the Poisson difference.

For smaller $t$, the chance of backing up the final unbranched
segment before hitting its leaf is at most $C4^{-cW}$ by
gambler's ruin. Without such a retreat, the same Poisson bound
with remaining distance one applies. Thus the tail from the
penultimate position is at most $C\exp(-c t^{2/3})$ uniformly.
The number of bad episodes needed has a geometric upper tail
by the first paragraph. Bound this number by $\ceil{\sqrt t}$
and use a union bound for any of the intervening durations being
larger than $t/(2\ceil{\sqrt t})$. Adjusting the constants
gives the claimed bound.
\end{proof}

\section{Spreading and rapid mixing from a blank}
\begin{proposition}\label{spread}
Under the assumptions of the preceding section, uniformly from
configurations with a blank or a bad site, the distance to
equilibrium is $o(1)$ at time $C L\log L$.
\end{proposition}
The proof uses only the return estimate, a high-density spreading
argument, and entropy decay on small boxes. We give details
because a global spectral gap estimate by itself loses a factor
of the volume for an arbitrary starting symbol configuration.

\subsection{Propagation along one line}
For each ring use an independent uniform mark on $[0,1]$.
Whenever the partition class contains blanks, marks in $[0,q]$
produce a blank. For a time step of length $H=200$ call a site
good if its clock rings at least once and every mark is at most
$q$. These events are independent over sites and steps with
probability
\[
 g=e^{-pH}-e^{-H}.
\]
A blank on a good site persists throughout the step and propagates
by its end to a good nearest neighbor. On a given horizontal or
vertical line realize each good indicator as the disjunction of
four independent bits with success probability $1-(1-g)^{1/4}$,
using auxiliary randomness conditional on the indicator. Use two
for outgoing and two for incoming bonds in that time step. A bond
from $i$ to $i\pm1$ is open if its designated bit at each endpoint
is one. Both endpoints of every open bond are good. The bonds are
independent, each of success probability
$\rho=(1-(1-g)^{1/4})^2$, since the incidence bits are disjoint.

\begin{lemma}\label{cross}
For $n$ such steps and a displacement $z$ with $|z|\le n/3$
and $z\equiv n\bmod 2$, the probability of an oriented open path
from one starting point to the specified endpoint is at least
$1/2$. Here $2n+1<L$ so the line can be treated as an interval.
\end{lemma}
\begin{proof}
Use the planar contour argument for oriented percolation
\cite{dur}. Rotate coordinates so paths use east and north
steps in the rectangle with sides $a=(n+z)/2,\ b=(n-z)/2$.
These are within a factor two. Color vertices reachable from
the southwest corner black and the others white. In the absence
of a crossing the northeast corner is white. Across each edge
with different colors draw the dual unit segment oriented with
black on the right, continuing to a half-cell outside at the
boundary. At an interior dual vertex incoming and outgoing
counts agree, by alternation of color changes around a face.
On the left and top arc from southwest to northeast there is
one more entrance than exit, by the colors at the corners.
Thus there is a directed dual path from that arc to the bottom
and right arc. Erase loops. Every east or south step crosses
a closed primal edge, since it is directed out of the black set
in the primal graph.

For a path of length $m$ at least $m/4$ steps are east or south.
For adjacent sides this follows from the signs of both net
displacements. For opposite sides the forward displacement across
the rectangle is at least $\min(a,b)+1$. If $m$ exceeds
$2(\max(a,b)+1)$ the possible loss in the other coordinate
is at most $m/2$. These bounds give the assertion in both
cases. There are at most $20(m+1)$ possible starting segments,
since for adjacent sides the start must be within $m+1$ of
the common corner and for opposite sides the boundary length
is $O(m)$. The failure probability is at most
\[
 \sum_{m\ge1}20(m+1)4^m(1-\rho)^{m/4}<1/2
\]
for the chosen constants. All crossed edges along a simple
path are distinct.
\end{proof}

\subsection{Covering the torus}
Partition each coordinate into intervals of lengths between
$b=\ceil{K\log L}$ and $2b$, with $K$ a sufficiently large
absolute constant. Call a resulting box column-rich if at least
$b/16$ distinct columns in the box contain a blank there, and
define row-rich symmetrically. In $n=18b$ steps a single blank
can make its own box column-rich with probability at least an
absolute $c_0>0$. Indeed on the starting row there are at least
$\floor{b/2}$ endpoints of the correct parity. The expected
number reached by open paths is at least $\floor{b/2}/2$
by Lemma~\ref{cross}, and the number is at most $2b$.

From a column-rich box choose a blank in each of $\ceil{b/16}$
distinct columns. The corresponding vertical lines have independent
future good events. In $n$ more steps the box and each vertical
neighbor are row-rich except with probability at most
$3(1-c_0)^{\ceil{b/16}}$, by applying the same argument to each
target separately. The displacement is at most $4b$. Horizontal
propagation for the next $n$ steps gives column-rich boxes.
At each use of the estimate require actual open paths for the
specified successes, including propagation to the source box.
The seeds and boxes can be selected using the past only. A union
bound suffices for distinct source boxes.

After $O(L/b)$ pairs of propagations all boxes are column-rich
at a common time, except for probability $o(1)$ conditional on
the initial successful spread along one row. The total time for
this trial is $O(L)$. Continue the alternating steps from all
boxes for up to $L^3$ units of time. The same union bound gives
failure probability $o(1)$ if $K$ is large, even counting all
boxes and steps. Throughout each successful propagation from a
box to itself some blank is present within distance $18b$ of the
box, including times between step endpoints. This follows by
following the open path and using persistence during each step.

Use a second partition into disjoint larger boxes with side lengths
between $300b$ and $600b$. Each contains two small boxes whose
$18b$ neighborhoods are disjoint and internal. After successful
covering, every larger box therefore has at least two blanks
continuously for the above time interval with probability $1-o(1)$.

For clarity, we can arrange this conclusion on a deterministic
final time interval. Run up to $\ceil{C_2\log L}$ covering trials,
each starting at a blank, stopping the trials at the first successful
covering. Each trial has success probability bounded below given
its starting history. The waiting times for another blank between
failed trials are at most $(\log L)^8$ with probability $1-o(1)$.
Indeed every entrance to $U$ is at a bad configuration. Apply
Lemma~\ref{regen} at these entrance times and take a union bound
over the first $L^6$ rings, which cover the time horizon $L^3$
with probability tending to one by the Poisson tail bound. This
also covers a bad initial state. Consequently at a deterministic
time $t_0=C_3 L\log L$, and throughout the next $(\log L)^4$
time units, all larger boxes have at least two blanks with
probability tending to one, uniformly in the initial states
of Proposition~\ref{spread}.

\subsection{Equilibration}
For this last interval couple to a modified process which adds
an independent full refresh at rate one at each site whenever
all other sites of its larger box are active. It is reversible
and agrees with the original on the high-probability event just
proved. The modified Dirichlet form dominates a sum of independent
box forms. Within a box use the full refresh if a nearest neighbor
in the box is blank and the added refresh if all other sites in
the box are active. Include also a color refresh at every site,
reducing the sum by a factor two if needed for domination.
Indeed the original update always dominates the color refresh,
and does the full refresh in the facilitated case.

Each box form has gap bounded below uniformly. On coarse functions
repeat Lemma~\ref{bulk} and the comparison in Proposition~\ref{gap}
with the added refresh providing a rate at least $q$ to leave
the all-active set and reverse rate at most $p$. Color fluctuations
are controlled by the color refresh. For a finite probability
space with least atom $a$, one has
\[
 \Ent(f^2)\le 2(2+\log(1/a))\,\Var(f),\qquad f\ge0 .
\]
Indeed normalize $\E f^2=1$ and bound
$s^2\log s^2-s^2+1$ by $(2+\log(1/a))(s-1)^2$
via the second derivative on $[0,a^{-1/2}]$. Also
$\E (f-1)^2\le2\Var(f)$. Tensorization of entropy on the
disjoint boxes now gives
$\Ent_{\pi_L}(f^2)\le C b^2\Dir_{\rm mod}(f,f)$.
Here $\Ent(g)=\E(g\log g)-(\E g)\log(\E g)$.
The inequality
$(u-w)(\log u-\log w)\ge4(\sqrt u-\sqrt w)^2$
gives entropy decay at rate $c/b^2$ for the modified chain.
Initial relative entropy is at most $L^2\log|\Sigma|$.
After $(\log L)^4$ time units the total-variation distance
is $o(1)$ by Pinsker's inequality. We used the unconditional
modified evolution starting at time $t_0$, so no conditioning
on its future is necessary. The coupling proves
Proposition~\ref{spread}.

\section{Drawing trees with local checks}
We give the implementation because allowing the table to depend
on the side length would change the problem. A track below is
just a finite component of the classical letter. All computations
are static certificates in the active labels. The stochastic rule
never needs to know $L$.

\subsection{Forcing a square grid}
We recall the grid construction from the companion draft on
periodic spectra. Mark columns by bits constant vertically and
rows by bits constant horizontally. To force a column mark use
a row-constant pair $(a_j,b_j)$ equal to $(2,1)$ or $(1,3)$,
digits $1\le d_{ij}\le6$ and integer carries $|c_{ij}|\le40$.
Except before a marked column, require
\[
 a_j d_{ij}-b_j d_{i,j+1}=c_{i+1,j}-c_{ij}.
\]
With no marked column the positive row sums would cycle by
multiplications by $2$ and $1/3$, impossible. This is a reset
version of the multiplication idea in aperiodic tiling
\cite{culik}. Conversely let $h$ be nearest to $L\log_6 2$ and
$u_j=6^{\{jh/L\}}$. Use $(1,3)$ when the fractional part wraps,
$(2,1)$ otherwise. With $r$ the offset from the last mark use
\[
 d_{ij}=\floor{(r+1)u_j}-\floor{r u_j},\qquad
 c_{ij}=a_j\floor{r u_j}-b_j\floor{r u_{j+1}} .
\]
These work for every nonempty marking since
$|\log(b_j u_{j+1}/(a_j u_j))|\le(\log 6)/(2L)$ and
$4+12L(\exp((\log 6)/(2L))-1)<40$. Use a transposed copy
for rows. Put a bit constant on northeast diagonals, one at
every intersection, and wherever it is one require the two
mark bits to agree. Following the diagonal from each intersection
shows the next parallel marks in the two directions are equally
far away. All spacings are therefore one common $W\mid L$.
Conversely every such grid is possible by lighting exactly the
diagonals through intersections. A fixed minimum spacing $W_0$
may be imposed. In particular a single square is available at
every $L\ge W_0$.

\subsection{The output to be represented}
Take a deterministic program which commits successive finite lists
of rational atoms with equal weights, of lengths $M=2^k\ge2$.
A one-atom list can be doubled. One track holds the last committed
output while work proceeds on the next. At each commit the completed
buffer becomes the output. This can be done by ordinary tape copying,
switching the roles of two buffers with one state bit. We use the
last list at transition number $t=\floor{\log_2 W}$, starting with
a default list. We may assume $M\le t+2$ at large $t$ by writing
at least one symbol per atom. Any fixed program computing a sequence
of such lists can ensure each list lasts for a finite positive
number of transitions.

Use one of two conventions, with $x_j$ the displayed atoms.
In the macroscopic case take $1\le x_j\le2$. In the window case
clip the atoms to $[-r_W,r_W]$ for $r_W=\floor{\sqrt t}$.
The desired depths for $0\le j<M$ are
\begin{equation}\label{depths}
 Y_{W,j}=
 \begin{cases}
 A_W x_j &\text{in the macroscopic case},\\
 A_W+B_W x_j &\text{in the window case}.
 \end{cases}
\end{equation}
We will realize these within $O(W)$ edges. Only an upper bound
polynomial in $\log W$ on the space and time of the
\emph{layout computation} will be needed. It includes a simulation
of $t$ transitions, irrespective of how much longer the program
needs for a new output.

\begin{lemma}\label{tree}
Finite local checks can force in each square a rooted tree with a
common initial path to a first fork, then a subdivided complete
binary tree of $k$ levels, then one unbranched path per leaf.
The following properties hold for all sufficiently large $W$.
\begin{enumerate}
\item The distances from the root to the $M$ leaves are
$Y_{W,j}+O(W)$ uniformly in $j$. Each final unbranched path
contains at least $W/2$ edges.
\item Measured from the first fork, every leaf is at distance
at most $A_W+O(W)$ in the macroscopic case, and
$O((1+\log W)B_W)$ in the window case.
\item The subdivided binary part, cut at a common distance
along each last arm before its variable terminal length,
is symmetric under a group transitive on its cut points.
Each cut point is at least $\floor{\sqrt W}$ edges past
the last fork.
\end{enumerate}
\end{lemma}
\begin{proof}
First describe the planar drawing, then the local encoding.
Coordinates start at the southwest corner. Write
$h=\floor{\sqrt W}$ and $H_0=4h$. Reserve the last column
for spectators and a left strip of width $b_W$ polynomial in
$\log W$ for connections. The middle strip has width
$W-1-b_W$. A horizontal path there traverses consecutive rows
alternately in opposite directions, turning vertically at the
ends. Use a positive odd number $h_0$ of bottom rows for the
initial path, starting at the bottom right and ending on the
left. For each leaf use a positive odd number $h_j'$ of rows,
starting at the left and ending at the right next to a spectator.
Choose these numbers to within two of the following quantities
by rounding to positive odd integers:
\[
\begin{array}{c|cc}
 & h_0 & h_j'\\ \hline
 \text{macroscopic} & \sqrt W & (x_j-1)\sqrt W\\
 \text{window} & \sqrt W-(r_W+1)W^{\beta} &(r_W+1+x_j)W^{\beta}.
\end{array}
\]
For implementation, approximate the displayed numbers to within
$1/4$ before rounding to the nearest positive odd integer. With
fixed rational $\beta$, bisection and integer powering compute
$W^\beta$ and $\sqrt W$ within $1/(32(r_W+2))$ in polynomial
time in the bit length, sufficient even after multiplication.
Since $(1+r_W)W^\beta=o(\sqrt W)$, every initial height is positive
for large $W$. Above the
initial path take $M$ consecutive bands of height $H_0$.
The terminal path for $j$ starts on the center row
$y_j=h_0+jH_0+H_0/2$ of its band and uses rows upwards.
These paths fit since $h_j'\le 2h$ and $h_0+MH_0<W$ eventually.

For each depth of internal vertices choose a distinct increasing
column of the left strip, strictly to the right of column zero.
A vertex for a consecutive group of leaves lies at the average
of their center rows. This is integral. Draw its two edges first
vertically in opposite directions to the center rows of its two
halves and then horizontally right to the next fork column, or
to the start of the corresponding terminal path. Groups at a
fixed level use disjoint vertical ranges. The entering edge of
each fork arrives from the left. Connect the end of the initial
path leftwards on its last row to column zero, then up column
zero and right to the first fork. These routes intersect only
at prescribed junctions. Neighboring vertices are joined only
when their edge labels specify a bond. At each level both arms
have the same length across the whole level. Make the cut just
at entry to the terminal paths. The final vertical part alone
has length $H_0/2$. Connection lengths on one route are
$O(Mh+b_W+h_0)$, and replacing $W$ by the actual width in
the traversals costs $O((b_W+1)\sqrt W)$ edges. Both errors
are $o(W)$, proving the estimates.

Here are details ensuring that the drawing is forced by a finite
alphabet. In each square initialize the first row with binary one
and add one going up each row, with the low bit at the left.
A carry bit across adjacent cells suffices. The last row thus
contains $W$ in binary. Copy it down on a separate track
constant in each column, removing high zero padding by a scan.
A scan stores a finite automaton state at each cell and checks
the initial state, adjacent transitions and terminal state.
The bottom row now initializes a deterministic tape computation
on this input. Each next row uses the preceding tape cell and
its two neighbors to check a transition, with head state stored
on the scanned cell. The specified initial configuration gives
uniqueness by induction. Boundary crossings are forbidden and
a finished computation idles.

The computation outputs a list of descriptors, one for column
zero and one for each fork column. In order from the left each
descriptor occupies a block of columns. Its first column is the
designated column and the rest are the gap before the next
designated column or the middle strip. A descriptor contains
the vertical run lists of the required vertex and edge types
on the designated column and in its gap. The latter columns
are all identical within the gap. These lists specify the
vertical segments, bends, forks and horizontal connectors just
described. They depend on the ordering of the designated columns,
never on the precise gap widths. Include a final run list for
the middle strip specifying the initial and terminal row ranges.
Within each range the direction alternates by row parity relative
to the starting row. A finite set of flags for first and last
row, direction, and first and last column gives the bends,
root, incoming connections and leaves, including a one-row
range. The last column reads the leaf flag immediately to its
left to mark spectators.

More explicitly, encode each run endpoint as a horizontal field
with enough bits for $W$ and delimiters. Copy the completed
descriptor string from the last computation row vertically
through the square on an independent track. In every endpoint
field keep another copy of the running row counter, initialized
at the bottom and incremented vertically using a horizontal
carry in that field. Comparing these bits to the copied endpoint
bits identifies the run containing the current row by a finite
scan. The selected finite types can be copied horizontally back
across the descriptor. Copy the middle-strip flags through the
remaining unallocated columns. This encodes variable-length
vertical segments without an unbounded alphabet or a separate
track for each fork.

The descriptor lengths determine $b_W$. There are at most
$O((t+2)^2)$ runs and a polynomial in $t+1$ bits, so $b_W$
is polynomial in $t+1$. The tape program computes this list
in polynomial time in $t+1$ by binary arithmetic, comparisons
of integer powers for rounding, and simulation of the prescribed
$t$ steps. It can thus finish within the square. For an effective
construction at small widths one may simply require a finished
tableau and successful geometric size checks, including positive
heights, enough rows for the bands and at least $W/2+1$ middle
columns. Reject any width failing them. All sufficiently large
widths pass. The estimates hold after adjusting constants for
finitely many smaller allowed widths.
\end{proof}

\section{The profile estimate}
Let $Y_W$ have the uniform law on the list \eqref{depths}, counting
repetitions. Put $e_L=L^{1+\beta/2}$. Then
$L\log L=o(e_L)$ and $e_L=o(B_L)$, so both the recovery time
and the rounding cost fit strictly inside the window. The following comparison applies
to varying lists with no convergence assumption.

\begin{proposition}\label{sandwich}
There are numbers $\epsilon_L\to0$ such that at every $u\ge0$
and every sufficiently large size,
\[
 \pr(Y_L>vu+e_L)-\epsilon_L
 \ \le\ d_L(u)\ \le\
 \pr(Y_L>vu-e_L)+\epsilon_L .
\]
\end{proposition}
\begin{proof}
First follow one tree walk from any vertex to its first leaf,
with hitting time $\tau$. Write $D$ for its maximum depth,
$d_0$ for the starting depth and $d_\tau$ for its final depth.
The expected time is at most $D/v$ by the lower bound on
the drift, stopping first at a bounded time. The depth
martingale has expected quadratic variation at most $2\E\tau$
up to absorption, since jumps have size one and total rate at
most $9/5$. The drift is $v$ except for a bounded excess at
the root and forks. There are $k+1$ exceptional depth levels
including the root, since the arms at a given level have equal
length. The expected occupation time of any single depth level
is bounded by a constant. From each visit the probability of
departing forward and never returning before absorption is at
least $(4/5)(1-1/4)$, by the downward hitting probability
for the biased walk, and the mean holding time is at most $5/4$.
Consequently
\begin{equation}\label{drift}
 \E |v\tau-(d_\tau-d_0)|\le C(\sqrt D+k+1).
\end{equation}

From the root the first cut point reached is uniform on the
$M$ choices by symmetry of the truncated tree with absorbing
cut points. From there the probability of returning to its
last fork before reaching the corresponding leaf is at most
$4^{-\floor{\sqrt W}}$. Couple $Y_W$ by using this first cut
point. Lemma~\ref{tree} and \eqref{drift} then give
\[
 \pr\bigl(|v\tau-Y_W|>e_W/4\bigr)=o(1).
\]
Start the full system on the single square of width $L$ with
its position at the root. Until this first leaf the system
remains in $U$, which has equilibrium probability $p^{L^2}$.
This proves the lower estimate.

For the upper estimate start anywhere. From a clean state, the
time to the first bad site is bounded by the first leaf time on
one chosen tree. The independent walks may be continued separately
for this comparison. With $W=L$, a position on the common
initial path has leaf time stochastically dominated by the one
from the root, since the latter must pass through it. Starting
after the first fork the remaining depth is at most
$\min_j Y_{L,j}+O(L)$ in the macroscopic case and $o(A_L)$
in the window case. For any proper divisor $W$ the remaining
depth even from the root is at most
\[
 (2+o(1))(L/2)^{3/2}< (1-o(1)) A_L
\]
for all large $L$, with a fixed fractional margin. This uses
the uniform depth estimates as $W\to\infty$ and a constant
bound for bounded $W$. In either of the latter cases
\eqref{drift} gives $v\tau\le\min_j Y_{L,j}+e_L/4$ except
with probability $o(1)$ uniformly, since $D=O(L^{3/2})$.

Upon a bad site or blank, Proposition~\ref{spread} bounds
the further time to distance $o(1)$ by $C L\log L=o(e_L)$
uniformly. Apply the strong Markov property at the first such
time and contract total variation thereafter. For $u$ earlier
than this extra time the claimed upper bound is trivial.
Combining the comparisons gives the upper estimate with an error
independent of $u$.
\end{proof}

\section{Universality and the decision problem}
\begin{proof}[Proof of Theorem~\ref{profiles}]
Work in the window convention. All depths are $A_L+o(A_L)$,
so Proposition~\ref{sandwich} gives cutoff whether or not the
lists converge. Any computable sequence of rational probabilities
with finite rational support can be converted effectively into
lists with equal weights and length a power of two, with errors
in total variation tending to zero. Round the masses on a fine
dyadic mesh and distribute the remaining units among the atoms.
Use these successive lists as committed outputs. Every sufficiently
late commit occurs for some integer $L$, since $\floor{\log_2 L}$
takes every nonnegative integer, and each occurs only at finitely
many sizes. If the sequence converges weakly to a law on $\R$,
clipping at $\pm r_L$ preserves this limit by
tightness. As $e_L/B_L\to0$, the sandwich gives
\eqref{window} at all continuity points.

Instead, take a program enumerating all finite dyadic lists with
rational entries, with every list repeated infinitely often.
Given any probability law on $\R$, choose a subsequence of
commits converging weakly to it by density and take sizes displaying
these commits. The same argument applies. The subsequence need
not be computable.

Conversely for any such local rule the distance at any computable
nonnegative time is a computable real, uniformly at finite sizes,
by the finite matrix exponential and a finite maximum. If
\eqref{window} holds, approximate $1-d_L$ on the $s$-grid of
mesh $1/L$ in $[-L,L]$ within $1/L$ by rationals, using zero
for negative physical times. Make them nondecreasing by running
maxima and clip to $[0,1]$. Place the successive increments at
the mesh points and the remaining mass at the right endpoint.
This gives a computable sequence of rational probability measures.
At each continuity point, comparison to fixed nearby continuity
points from both sides proves convergence of its distribution
functions. This gives weak convergence to the required law.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{decide}]
In the macroscopic convention the same dense enumeration on
$[1,2]$ proves the subsequence assertion. In all cases here
$t_L(1/4)\asymp A_L$. We detail the reduction for the decision
statement. Let a $\Pi^0_3$ condition on an input $e$ be given as
\[
 \forall i\ \exists j\ \forall n\ R(e,i,j,n)
\]
with a decidable predicate and natural numbers starting at zero.
At stage $s$ put
\[
 c(i,s)=\min\big(\{j\le s:\ \forall n\le s,\ R(e,i,j,n)\}
                         \cup\{s+1\}\big).
\]
Each row stabilizes exactly when it has a permanent witness,
and otherwise tends to infinity. For $s\ge1$ put
\[
 m_s=1+\min\big(\{i<s:c(i,s)\ne c(i,s-1)\}\cup\{s\}\big).
\]
Then $m_s\to\infty$ exactly when the original condition holds.
Commit the two-atom lists $(1,1+1/m_s)$. If $m_s\to\infty$,
the sandwich gives cutoff at $A_L/v$. Otherwise a fixed $m$
occurs along infinitely many commits. At the corresponding sizes
the distances on the macroscopic scale tend to $1/2$ strictly
between $1$ and $1+1/m$. Comparing at two distinct interior
points shows that $t_L(1/4)/t_L(3/4)$ stays away from one
on this subsequence. This is an effective many-one reduction
with the claimed promises by Proposition~\ref{gap}.

For the upper bound, irreducibility at each admissible size is
a decidable finite graph test. In an irreducible continuous-time
chain all transition probabilities at positive times are positive.
Total variation contracts strictly over any positive time interval
unless already zero. Thus $t_L(a)$ is computable at every rational
$0<a<1$, by strict bracketing, with the trivial initial case
decided directly. On reducible inputs use dummy times and require
irreducibility separately. The divergence of $t_L(1/4)$ and
convergence of the ratios to one for rational $0<a<1/2$ are
$\Pi^0_3$ conditions. Indeed use rational approximations to the
times and ratios within $1/L$ at each size, ignoring the finitely
many zero denominators for each $a$, and the usual
$\forall\,\exists\,\forall$ tests for divergence or convergence.
Rational thresholds suffice by monotonicity. This gives the
matching upper bound.
\end{proof}

The construction allows a particularly simple illustration.
The repeated list $(-1,1)$ in the window convention gives cutoff
with a limiting plateau at distance $1/2$ over $-1<s<1$.
In the macroscopic convention $(1,2)$ gives a plateau of
macroscopic duration and no cutoff. Both examples have the same
lower bound on the equilibrium spectral gap.

\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.

\end{document}